\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\sinc}{sinc}
\newcommand{\E}{\mathbb E}
\newcommand{\fl}[1]{\lfloor#1\rfloor}
\newcommand{\ce}[1]{\lceil#1\rceil}
\newcommand{\D}{\,d}
\title{Sharp strict log-concavity for finite Almkvist products}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $A(j)$ count partitions of $j$ into parts at most $n$, each occurring fewer than $r$ times. For every $r\ge2$ and $n\ge21$ we prove strict log-concavity at every index from $58$ to $(r-1)n(n+1)/2-58$. Both constants are sharp already for $r=3$. We tilt the distribution of the partition size to put the chosen index at its mean. A variance bound for the characteristic function of a truncated geometric variable then controls the Fourier integral for a second difference. The proof combines uniform analytic estimates with exact coefficient comparisons and certified finite sums.
\end{abstract}

\section{Introduction}
For integers $r\ge2$, $n\ge1$ write
\[
 P_{r,n}(q)=\prod_{k=1}^n\frac{1-q^{rk}}{1-q^k}
 =\sum_{j=0}^D A_{r,n}(j)q^j,\qquad D=(r-1)n(n+1)/2.
\]
Almkvist \cite{Almkvist1985,Almkvist1989} conjectured unimodality for all $n$ when $r$ is even and for $n\ge11$ when $r$ is odd. Mao, Shi and Zhu \cite[Theorem~1.2]{MaoShiZhu} proved this conjecture. We ask where the ratios of consecutive coefficients strictly decrease. Some indices must be excluded since $A(0)=A(1)=1\le A(2)$ for $n\ge2$, where $A=A_{r,n}$.

\begin{theorem}\label{main}
For every $r\ge2$ and $n\ge21$,
\[
 \Delta(j):=A(j)^2-A(j-1)A(j+1)>0
 \qquad(58\le j\le D-58,\ j\in\mathbb Z).
\]
Neither $21$ nor $58$ can be decreased.
\end{theorem}

For $n\ge j+1$ the three coefficients agree with those of
$\prod_{k\ge1}(1-q^{rk})/(1-q^k)=\prod_{r\nmid k}(1-q^k)^{-1}$,
the generating function for $r$-regular partitions. The sharp quadratic thresholds for these partitions have maximum $58$ at $r=3$ \cite[Theorem~1.1 and Table~1]{Zheng}. See also Dong and Ji \cite{DongJi}. Theorem~\ref{main} gives the same distance even when the largest part restriction changes all three coefficients, including near the center with $n=21$ and $r$ arbitrarily large.

Sharpness follows from two examples with $r=3$.
\[
\begin{array}{c|rrr|r}
(n,j)&A(j-1)&A(j)&A(j+1)&\Delta(j)\\\hline
(20,59)&42431&47045&52165&-181090\\
(58,57)&51449&58338&66150&-29106
\end{array}
\]
Both rows follow by replacing $a_i$ by $a_i+a_{i-k}+a_{i-2k}$ simultaneously through degree $j+1$ for $k=1,\ldots,n$, starting from $1$ with negative subscripts zero. The first index lies in $[58,420-58]$. The second gives the endpoint obstruction for every $n\ge58$.

\section{Reduction to a second difference}
Complementing each multiplicity $a$ to $r-1-a$ gives $A(D-j)=A(j)$. Henceforth take $n\ge21$ and $58\le j\le D/2$. Decimals denote exact rationals. See the appendix for computational details.

\begin{lemma}\label{finite}
We have $\Delta(j)>0$ if $rn<2400$ or $j\le J_r$, where $J_r=16500$ for $r\le8$ and $5940$ otherwise.
\end{lemma}
\begin{proof}
Allow $\infty$ in either parameter to remove that restriction. The arrays $A_{r,n}$ increase coefficientwise in both parameters by inclusion. Thus for lower and upper arrays $a,b$ it suffices to check
\[
 T(a,b,h):\qquad a_i^2>b_{i-1}b_{i+1}\quad(58\le i\le h).
\]
Keep degrees through at least $h+1$. Starting from $1$, add part $k$ by $a_i\gets a_i+a_{i-k}$ in increasing order for $i\ge k$, then $a_i\gets a_i-a_{i-rk}$ in decreasing order for $i\ge rk$. These passes multiply by $(1-q^k)^{-1}$ and $1-q^{rk}$. Omit the latter for $r=\infty$ and stop at the array degree for $n=\infty$.

Set $E=3600,1400,100$ for $r\le8$, $9\le r\le1200$, $r>1200$, respectively. The following tests pass.
\begin{enumerate}
\item For $2\le r\le3900$, $21\le n\le E$ check $T(A,A,h)$ with $h=\fl{D/2}$ if $rn<2400$ and $h=\min(\fl{D/2},J_r)$ otherwise.
\item For $2\le r<1200$ check $T(A_{r,E},A_{r,\infty},J_r)$.
\item Check $T(A_{s,n},A_{\infty,n},5940)$ with $s=3900$ for $21\le n\le100$ and $s=1200$ for $101\le n\le1400$. Also check
$T(A_{1200,1400},A_{\infty,\infty},5940)$.
\end{enumerate}
Step 1 covers $rn<2400$ since then $r\le114$, $n\le1199$. Step 2 extends the lengths for $r<1200$. Step 3 extends the caps at each indicated length and covers the entire quadrant $r\ge1200$, $n\ge1400$.
\end{proof}

Take independent $X_k$ with probabilities proportional to $e^{-tka}$ at $a=0,\ldots,r-1$. Put $Y_k=kX_k$, $S=\sum Y_k$, $v_k=\operatorname{Var}Y_k$, $V=\sum v_k$. There is a unique $t\ge0$ with $\E S=j$ since the mean decreases from $D/2$ to zero with derivative $-V$. Removing the cap for $t>0$ gives
\[
 j\le\sum_{k\ge1}\frac{k}{e^{kt}-1}
 \le t^{-2}\int_0^\infty\frac{y\D y}{e^y-1}=t^{-2}\zeta(2)
\]
by monotonicity and geometric expansion. We use $3.14<\pi<3.142$ and $\zeta(2)<1.65$, $\zeta(3)<1.21$, $\zeta(4)<1.083$ (sum through $20$ and integrate the tail). Outside Lemma~\ref{finite},
\begin{equation}\label{range}
 rn\ge2400,\qquad t\le1/60,\qquad t\le1/100\ \text{if }r\le8.
\end{equation}

Write $\phi_k=\E e^{i\theta(Y_k-\E Y_k)}$, $\Phi=\prod\phi_k$. For $p_i=A(i)e^{-ti}/P_{r,n}(e^{-t})$, Fourier inversion at the integer mean gives
\[
 I:=V^{3/2}\int_0^\pi 2(1-\cos\theta)\Re\Phi\D\theta
 =\pi V^{3/2}(2p_j-p_{j-1}-p_{j+1}).
\]
Thus $I>0$ implies $\Delta(j)>0$ by $p_j>\sqrt{p_{j-1}p_{j+1}}$ and cancellation of the tilt. In $x=\theta\sqrt V$ the weight becomes $x^2\sinc^2(\theta/2)\D x$, where $\sinc y=\sin(y)/y$ with value $1$ at zero. We bound errors with $x^2|\Phi|$ unless stated otherwise.

For $nt\le2$ the multiplicity cap can determine the variance scale even at $k=n$. For $nt>2$ the significant factors have $k$ of order $1/t$ or smaller.

\section{Fourier estimates}
Define, with removable singularities filled in,
\begin{align*}
 U(s)&=(2\sinh(s/2))^{-2},\quad f(s)=s^2U(s),\quad g(s)=1-f(s),\\
 h(s)&=s^3\sum_{\ell\ge1}\ell^2e^{-\ell s}
 =\frac{s^3\cosh(s/2)}{4\sinh^3(s/2)}.
\end{align*}
Then $g$ increases since $\sinh y/y$ increases. Also $h$ decreases from $2$ by logarithmic differentiation and $s(\cosh s+2)\ge3\sinh s$ termwise. Twice differentiating the log normalizer gives, for $s=kt$,
\begin{equation}\label{var}
 v_k=t^{-2}(g(rs)-g(s)),\qquad u_k=v_k/k^2=U(s)-r^2U(rs).
\end{equation}
The derivatives of $u_k$ and $g(s)/s^2$ in $s$ are $(h(rs)-h(s))/s^3$ and $(h(s)-2)/s^3$. Thus both decrease from their limits $(r^2-1)/12$ and $1/12$.

\begin{lemma}\label{mod}
For $y=k\theta/2$ one has
$|\phi_k|^2\le(1+4u_k\sin^2y)^{-1}=(1+v_k\theta^2\sinc^2 y)^{-1}$.
\end{lemma}
\begin{proof}
For $s>0$ the squared modulus equals
$(1+4U(rs)\sin^2(ry))/(1+4U(s)\sin^2y)$ by geometric summation. By \eqref{var} it suffices to show
$\sin^2(ry)(1+4u_k\sin^2 y)\le r^2\sin^2 y$ on $[0,\pi/2]$ by symmetry. For $0<y<\pi/r$,
\[
 r^2\csc^2(ry)-\csc^2y
 =\sum_{l=1}^{r-1}\csc^2(y+l\pi/r)\ge(r^2-1)/3\ge4u_k.
\]
Twice logarithmically differentiate the sine product from factoring $z^r-1$ at $z=e^{2iy}$. The sum is even and convex on $(-\pi/r,\pi/r)$, with minimum given by the limit at zero. For $y\ge\pi/r$, $\sin y\ge2/r$ gives $(r^2-4u_k)\sin^2y\ge1$. Continuity includes $t=0$.
\end{proof}

For $t>0$ expansion of the logarithms of the geometric factors with their linear terms removed gives the continuous argument from zero
\[
 \arg\phi_k=G(rs,\theta/t)-G(s,\theta/t),\quad
 G(s,z)=\sum_{\ell\ge1}e^{-\ell s}\frac{\ell sz-\sin(\ell sz)}{\ell}.
\]
For $z\ge0$, $0\le G(s,z)\le h(s)z^3/6$, so $|\arg\phi_k|\le h(s)(\theta/t)^3/6$ for $\theta\ge0$. Alternatively put $M_k=\E|Y_k-\E Y_k|^3$. For $\theta\ge0$, $v_k\theta^2<2$,
\begin{equation}\label{arg}
 \Re\phi_k\ge1-v_k\theta^2/2,\qquad
 |\arg\phi_k|\le\frac{M_k\theta^3}{6(1-v_k\theta^2/2)}
\end{equation}
by the quadratic cosine bound, $|y-\sin y|\le|y|^3/6$ and $|\arctan y|\le|y|$. The positive real part ensures agreement of arguments.

\begin{lemma}\label{center}
Set $X=2.3$. The contribution to $I$ from $0\le x\le X$ exceeds $.780$ provided
\begin{equation}\label{hyp}
 V\ge1000,\quad\max v_k\le V/6,\quad
 |\arg\Phi|\le1.57(x/X)^3\quad(0\le x\le X),
\end{equation}
where arguments are summed over factors.
\end{lemma}
\begin{proof}
Apply the chord of $\log(1-yx^2/2)$ on $[0,1/6]$ to $y=v_k/V$ in \eqref{arg}. Summing gives $|\Phi|\ge(1-x^2/12)^6$. The quartic upper bound for cosine gives $\sinc^2(y/2)\ge1-y^2/12$, hence $\sinc^2(\theta/2)\ge.999$. Since $1.57<\pi/2$, the contribution is at least
\[
 .999\int_0^X x^2(1-x^2/12)^6\cos(1.57(x/X)^3)\D x>.780.
\]
Here and below use cells $[x_i,x_{i+1}]$, $x_i=i/1000$, with exact weight $\int x^2\D x=(3i^2+3i+1)/(3\cdot10^9)$ per cell. Taking both decreasing factors at the right endpoint and replacing $\cos y$ there by $\max(0,1-y^2/2+y^4/24-y^6/720)$ gives a lower sum exceeding $.7822$.
\end{proof}

\section{Short products}
Assume \eqref{range} and $nt\le2$. Put
\[
 B=\min(1/t,nr/4),\quad c=tB,\quad d=nr/B,\quad a=n/B,\quad
 w_k=v_k/B^2,\quad T=V/B^2
\]
with $1/0=\infty$. Then $B\ge60$, $a\le2$ and either $d=4$, $0\le c\le1$ or $c=1$, $d\ge4$. For $p=k/n$ put $F=g(cdp)/c^2$, interpreted as $(dp)^2/12$ at zero tilt. By \eqref{var} and the decrease of $g(s)/s^2$,
\begin{equation}\label{sand}
 F-a^2p^2/12\le w_k\le F\le4/3,\qquad F\ge g(dp)\ge g(4p).
\end{equation}
Indeed $w_k=F-g(cap)/c^2$, and $F\le4p^2/3$ for $d=4$, $F\le1$ for $c=1$.

\begin{lemma}\label{third}
We have $M_k/B^3\le F^{3/2}\sqrt{C(cdp)}$, taking the first column with $s\le e$ in
\[
\begin{array}{c|rrrrrrr}
 e&2&3&4&5&6&8&\infty\\\hline
 C(s)&2.50&3.25&4.25&5.40&6.40&8&9
\end{array}
\]
\end{lemma}
\begin{proof}
Let $Z_l$ have density proportional to $e^{-ty}$ on $[0,l]$. Adding an independent $Z_k$ to $Y_k$ gives the law of $Z_{rk}$ by splitting at multiples of $k$. Conditional Jensen after centering bounds $M_k$ by the third absolute central moment of $Z_{rk}$. Its variance is $B^2F$, so by Cauchy--Schwarz it suffices to bound the standardized fourth moment of $Z_l$ by $C(tl)$.

The second and fourth derivatives of $\log((1-e^{-tl})/t)$ give the variance $g(s)/t^2$ and fourth cumulant (fourth central moment less three times the squared variance), where $s=tl$. Hence the standardized moment is
\[
 K=3+\frac{6-s^4(\cosh s+2)/(2(\cosh s-1)^2)}{g(s)^2}.
\]
In $(K-C)g(s)^2(\cosh s-1)^2$ the coefficients of $s^{2j}/(2j)!$ vanish below $j=4$ and thereafter equal
\[
 b_j=(9-C)(2^{2j-1}-2)+2j(2j-1)
 \left(C-3-\tfrac12(2j-2)(2j-3)\right).
\]
These are negative for $C=9$. For each finite column rational computation gives one sign change from nonpositive to positive through $j=40$ and
\[
 \sum_{j=4}^{40}b_j e^{2j}/(2j)!+12(2e)^{82}/82!<0.
\]
For $j>40$, $2^{2j-1}-2>(2j)^4$ by induction, so $0<b_j\le6\cdot2^{2j}$. The added term thus bounds the tail geometrically since $e\le8$. Dividing the series by the power at its first positive coefficient makes it nondecreasing. Negativity at $e$ suffices, with continuity at zero.
\end{proof}

\begin{lemma}\label{short}
Conditions \eqref{hyp} hold and the absolute contribution from $X\le x\le\pi\sqrt V/n$ is less than $.730$.
\end{lemma}
\begin{proof}
We tabulate $H\le V^2/\sum v_k^2$, $\alpha\ge n/\sqrt V$ and upper bounds $R$ on the error.
\[
\begin{array}{c|rrr}
 n&H&\alpha&R\\\hline
21\text{--}31&11&.17&.704\\
32\text{--}42&12&.21&.678\\
43\text{--}61&15&.25&.582\\
62\text{--}82&20&.27&.479\\
83\text{--}99&23&.28&.446\\
100\text{--}299&36&.30&.370\\
\ge300&40&.32&.371
\end{array}
\]
Split the first row into singletons. Write $n_0,n_1$ for row endpoints. Cover $d=4$ by hundredths in $c$ from $0$ to $1$, and $c=1$ by hundredths in $d$ from $4$ to $2000$, extending the last interval to infinity. Denote endpoints by subscripts $-,+$. For $n_1<300$ take $A_*=\min(2,n_1/60,d_+/9)\ge a$, since $rn\ge2400$ forces $r\ge9$. For $n_0=300$ take $A_*=2$.

In singleton rows use points $l=h=k/n_0$. Otherwise take
\[
 [l,h]=[(i-1)/200,\min(1,i/200+1/n_0)],\qquad i=1,\ldots,200.
\]
A bar denotes equal averaging. Indeed for uniform $y$ on $(0,1]$, $\ce{ny}/n$ is uniform on the desired points and lies in the indicated interval on the $i$th subinterval of length $1/200$.

Enclose $F$ by $F_-,U_p$ on each interval. For $d=4$ evaluate at $(p,c)=(l,c_+),(h,c_-)$ respectively by monotonicity of $g$ and $g(s)/s^2$, capping $U_p$ at $4h^2/3$. For $c=1$ use $g(ld_-),g(hd_+)$ with $g(\infty)=1$. Set
\[
 L_p=\max(0,F_--A_*^2h^2/12),\quad C_p=C(hc_+d_+),\quad T_0=n_0\overline{L_p}.
\]
The tests below pass, with $2/c_-^3=\infty$ at zero.
\begin{equation}\label{tests}
\begin{gathered}
 T_0\ge5,\quad T_0\ge6\max U_p,\quad A_*\le\alpha\sqrt{T_0},
 \quad T_0^2\ge Hn_0\overline{U_p^2},\\
 \frac{X^3n_0}{6T_0^{3/2}}
 \overline{\min\left(\frac2{c_-^3},
 \frac{U_p^{3/2}\sqrt{C_p}}{1-X^2U_p/(2T_0)}\right)}\le1.57.
\end{gathered}
\end{equation}
For efficiency start with each entire grid, bisecting failed intervals at the middle grid index rounded down. Keep the infinite endpoint on intervals ending at $2000$. No single cell requires subdivision.

By \eqref{sand}, $T\ge(n/n_0)T_0$ and $\sum w_k^2\le n\overline{U_p^2}$. These prove the variance bounds since $V=B^2T$ and $n/\sqrt V=a/\sqrt T$. Substituting $\theta=x/(B\sqrt T)$ into the geometric phase estimate with $h(kt)\le2$ and into \eqref{arg} with Lemma~\ref{third} gives the two alternatives in the minimum after extracting $x^3/(6T^{3/2})$. Since $n/T^{3/2}\le n_0/T_0^{3/2}$ this proves \eqref{hyp}.

Now $X<\pi\sqrt V/n$. For $\theta\le\pi/n$ the sine chord and quartic cosine bound give $\sinc^2(k\theta/2)\ge b(x)=\max(.405,1-\alpha^2x^2/12)$. For $y=x^2b(x)$ the function $\log(1+yp)/p=\int_0^y(1+sp)^{-1}\D s$ is convex decreasing. Apply Jensen at $p_k=v_k/V$ with weights $p_k$. Since $\sum p_k^2\le1/H$, Lemma~\ref{mod} gives
\[
 |\Phi|\le(1+x^2 b(x)/H)^{-H/2}.
\]
Integrate this majorant against $x^2\D x$ from $X$ to $25$ using the cells of Lemma~\ref{center}, with $x_i^2 b(x_{i+1})$ inside the parentheses. Add $25^3(.405\cdot25^2/H)^{-H/2}/(H-3)$ by dropping the $1$ beyond $25$. Extending the majorant to infinity gives the column $R$.
\end{proof}

Summing cosines gives, for $0<\theta\le\pi$,
\begin{equation}\label{sin}
 S_m:=\sum_{k=1}^m\sin^2(k\theta/2)
 =m/2+1/4-\frac{\sin((m+1/2)\theta)}{4\sin(\theta/2)}.
\end{equation}
\begin{lemma}\label{outer}
The absolute contribution from $\pi/n\le\theta\le\pi$ is below $.001$.
\end{lemma}
\begin{proof}
First let $n\ge800$. By \eqref{sand}, $g(4p)\ge p^2g(4)$ and $g(4)>.69$ give $u_k\ge.35(B/n)^2$. Also $S_n\ge n/3$ since the numerator in \eqref{sin} is nonpositive up to $2\pi/(n+1/2)$ and thereafter $\sin(\theta/2)\ge.99\pi/(n+1/2)$. Put $q=2B/n\ge1$. Using $\log(1+sy)\ge y\log(1+s)$ for $s\ge0$, $0\le y\le1$ in Lemma~\ref{mod} and $V\le4nB^2/3$, we get
\[
 V^{3/2}\int_{\pi/n}^\pi\theta^2|\Phi|\D\theta
 \le\frac{\pi^3}3(n^3/3)^{3/2}q^3(1+.35q^2)^{-n/6}<.001.
\]
The bound decreases in $q$, then at $q=1$ in $n$ by logarithmic differentiation. At $800$ use $\log(1.35)>.30$ and $e^{40}>10^{17}$.

For $n<800$, start at $m=21$, treat $m\le n\le M=m+\fl{m/10}$ and repeat with $m=M+1$ while $m<800$. Set
\[
 B_0=\max(60,\fl{m/2}),\quad\lambda=B/B_0\ge1,\quad R=\ce{2400/M},\quad P=6M.
\]
For $k\le m$ compute
\[
 l_k=B_0^2g(4k/M)/k^2-1/12>0,\quad
 b_k=\max(l_k,B_0^2g(Rk/B_0)/k^2-1/12).
\]
By \eqref{sand}, $u_k\ge\lambda^2l_k$ and $u_k\ge b_k$, using $dp=rk/B$, $r\ge R$ and the increase of $B^2g(Rk/B)$ in $B$.

The cells $\pi[i,i+1]/P$, $6\le i<P$, cover $[\pi/n,\pi]$. Bound $\sin^2(k\theta/2)$ below by $s_k=0$ if $[ik,(i+1)k]$ meets $2P\mathbb Z$, otherwise by the smaller endpoint bound. At distance $j$ from $2P\mathbb Z$ use $(z-z^3/6+z^5/120-z^7/5040)^2$ with $z=1.57j/P$ by the alternating series and monotonicity of sine up to $\pi/2$.

On every cell compute, over the same initial segment of $1,\ldots,m$,
\[
 D_i=\min\left(\prod_k(1+4b_ks_k),\prod_k(1+16l_ks_k)\right),
 \qquad\sum_k\frac{16l_ks_k}{1+16l_ks_k}\ge3.
\]
The sum test passes in every case. Stop early only when it passes and $D_i>10^{40}$. For $1\le\lambda\le2$, Lemma~\ref{mod} with $b_k$ gives $\lambda^3|\Phi|\le8/\sqrt{D_i}$. For $\lambda\ge2$ use $F_*(\lambda)=\lambda^3\prod_k(1+4\lambda^2l_ks_k)^{-1/2}$. Then
\[
 \frac{\lambda F_*'(\lambda)}{F_*(\lambda)}
 =3-\sum_k\frac{4\lambda^2l_ks_k}{1+4\lambda^2l_ks_k}\le0
\]
since each summand is nondecreasing. Thus $\lambda^3|\Phi|\le F_*(2)\le8/\sqrt{D_i}$ as omitted factors have modulus at most one. Using $V\le4MB_0^2\lambda^2/3$, $\pi^3<32$ and right endpoints for $\theta^2$ gives the verified bound
\[
 \frac{8\cdot32}{P^3}(4MB_0^2/3)^{3/2}
 \sum_{i=6}^{P-1}\frac{(i+1)^2}{\sqrt{D_i}}\le.000338770.
\]
\end{proof}

\section{Long products}
Assume \eqref{range} and $nt>2$. Set
\[
 L=1/t,\quad b=n/L,\quad W=V/L^3,\quad z=L\theta,\quad x=z\sqrt{LW}.
\]
Thus $L\ge60$, and $L\ge100$ for $r\le8$. Since $f(y)=y^2\sum_{\ell\ge1}\ell e^{-\ell y}$ and $h$ decrease, termwise integration and right sums give
\begin{align*}
 v_k/L^2&=g(rk/L)-g(k/L)\le f(k/L),&
 W&\le\int_0^\infty f=2\zeta(2)<3.3,\\
 |\arg\Phi|&\le L\min(2b,9.9)z^3/6,&
 \int_0^\infty h&=6\zeta(2)<9.9.
\end{align*}
Here we used the geometric phase estimate. For any sequence $d_k$ we have
\begin{equation}\label{step}
 L^{-1}\sum_{k=1}^n d_k=\int_0^b d_{\ce{Ly}}\D y,\qquad
 y\le\ce{Ly}/L\le y+1/L.
\end{equation}

\begin{lemma}\label{near}
Conditions \eqref{hyp} hold. The absolute contribution for $X\le x$ and $z\le.4$ is less than $.621$.
\end{lemma}
\begin{proof}
We first verify
\begin{equation}\label{W}
 LW\ge80,\qquad\frac{\min(2b,9.9)X^3}{6\sqrt L\,W^{3/2}}\le1.57,
 \qquad W\ge1.1\ \text{if }b\ge4.
\end{equation}
Set $\rho=\min(r,9)$. For $i=200,210,\ldots,800$ take $i/100\le b\le(i+10)/100$, extending the last interval to infinity. By $rbL\ge2400$ take $L\ge L_0$ with
\[
 L_0=\begin{cases}
 60&\rho=9,\\
 \max(100,\fl{240000/(\rho(i+10))})&\rho<9,\ i<800,\\
 100&\rho<9,\ i=800.
 \end{cases}
\]
Restricting \eqref{step} for $d_k=v_k/L^2$ to $y\le i/100$ gives
\[
 W\ge W_0=\frac1{1000}\sum_{j=0}^{10i-1}
 \left[g\left(\frac{\rho j}{1000}\right)-
 g\left(\frac{j+1+\ce{1000/L_0}}{1000}\right)\right].
\]
The checks in \eqref{W} pass at $L_0,W_0$ with $\min(2(i+10)/100,9.9)$ in the numerator and the last check for $i\ge400$. This proves \eqref{hyp} since $V=L^2(LW)$ and $v_k\le L^2$.

Next $\sum k^2v_k/(L^2V)\le25$. For $b\le4$ this is at most $16$. Otherwise \eqref{step} gives
\[
 \begin{aligned}
 L^{-5}\sum k^2v_k&\le\int_0^\infty(y+1/60)^2 f(y)\D y
 \\
 &=24\zeta(4)+12\zeta(3)/60+2\zeta(2)/3600<27.5.
 \end{aligned}
\]
Divide by $W\ge1.1$. Thus for $z\le.4$ the quantities $s_k=v_k\theta^2\sinc^2(k\theta/2)$ satisfy
\[
 s_k\le z^2\le q=\min(.16,x^2/80),\quad
 \sum s_k\ge x^2(1-25q/12)
\]
by $\sinc^2(y/2)\ge1-y^2/12$. Using $\frac12\log(1+s)\ge s/(2+s)$ for $s\ge0$ by differentiation, Lemma~\ref{mod} yields
\[
 |\Phi|\le\exp\left(-x^2\frac{1-25q/12}{2+q}\right).
\]
Here $X<.4\sqrt{LW}$. Integrating the majorant against $x^2\D x$ from $X$ to $12$ gives less than $.620$ on the cells of Lemma~\ref{center}, taking $x^2$ in the exponent at the left endpoint and $q$ at the right. Beyond $12$ use $\int_{12}^\infty x^2e^{-3.6x}\D x<.001$ since the majorant is at most $e^{-.3x^2}$.
\end{proof}

\begin{lemma}\label{middle}
The absolute contribution for $.4\le z\le\pi$ is below $.040$.
\end{lemma}
\begin{proof}
Each row gives lower bounds $\rho,L_0,b_0$ on $r,L,b$ and an upper bound on the contribution.
\[
\begin{array}{rrr|r}
 \rho&L_0&b_0&\text{bound}\\\hline
 2&100&6&.0013\\
 2&200&4&.00001\\
 2&300&2&.021\\
 3&100&4&.00016\\
 3&150&2&.0155\\
 5&100&2&.0076\\
 9&60&2&.038
\end{array}
\]
For $r=2$ split at $L=200,300$ using $b\ge1200/L$. For $r=3,4$ split at $150$ using $b\ge600/L$. The last rows cover $5\le r\le8$ and $r\ge9$.

For $0\le i<200b_0$, $i/200<y\le(i+1)/200$, $k=\ce{Ly}$ satisfies
\[
 k/L\le h_i=(i+1)/200+1/L_0,\quad
 v_k/L^2\ge v_i^*=\max(0,g(\rho i/200)-g(h_i)).
\]
For $j/100\le z\le(j+1)/100$, $40\le j\le314$, put $Y=(h_i(j+1)/200)^2$. Take $t_i=0$ if $Y\ge10$, otherwise
\[
 t_i=\max(0,1-Y/6+Y^2/120-Y^3/5040).
\]
The polynomial decreases on $[0,10]$ by differentiation and bounds $\sinc\sqrt Y$ below by the alternating remainder. Since $(k\theta/2)^2\le Y$, we have $\sinc^2(k\theta/2)\ge t_i^2$. Set
\[
 s_i^*=(j/100)^2v_i^*t_i^2,\qquad
 E_j=\frac{L_0}{200}\sum_i\frac{s_i^*}{2+s_i^*}.
\]
As in Lemma~\ref{near}, $-\log|\Phi|\ge\sum_k s_k/(2+s_k)$. Applying \eqref{step} on $0<y\le b_0$ gives $|\Phi|\le e^{-LE_j/L_0}$. All computed $E_j>2$, so $L^{3/2}e^{-LE_j/L_0}$ decreases for $L\ge L_0$. Since $x^2\D x\le6L^{3/2}z^2\D z$, the table follows by summing
\[
 6L_0^{3/2}\sum_{j=40}^{314}(j+1)^2e^{-E_j}/10^6,
\]
which covers the interval up to $3.15>\pi$.
\end{proof}

\begin{lemma}\label{far}
The absolute contribution for $\pi/L\le\theta\le\pi$ is below $.010$.
\end{lemma}
\begin{proof}
We prove $|\Phi|\le e^{-L\sigma}$ with the following lower bounds, requiring $r=2$ in the first two rows and otherwise using the conventions of Lemma~\ref{middle}.
\[
\begin{array}{rrr|r}
 \rho&L_0&b_0&\sigma\text{ bound}\\\hline
 2&100&5&.3235\\
 2&150&2&.2487\\
 3&100&2&.3114\\
 9&60&2&.5059
\end{array}
\]
For $r=2$, $L<150$ implies $b\ge1200/L>5$. The last two rows cover $3\le r\le8$ and $r\ge9$.

Take $u=i/100$ for $i=100b_0,100b_0-1,\ldots,41$. Put $m=\fl{Lu}\ge24$ and $\delta=1/(2L_0)$. Then
\[
 S_m\ge La(u),\quad
 a(u)=\max\{0,u/2-\delta-\max(.162(u+\delta),.506(1-u+\delta))\}.
\]
Indeed $|(m+1/2)/L-u|\le\delta$. For $\theta\ge2\pi/(m+1/2)$ the subtracted term in \eqref{sin} is at most $(m+1/2)/(4\cdot.99\pi)$ by the cubic sine bound. Otherwise a positive numerator requires $(m+1/2)\theta<\pi$ and is at most $\pi(1-u+\delta)$, while the denominator is at least $4\cdot.99\pi/(2L)$.

For $k\le m$, \eqref{var} and monotonicity in $kt$ and $r$ give $4u_k\ge y=4(g(\rho u)-g(u))/u^2$. For $r=2$ use $w(u)=y$ since $|\phi_k|^2=1-4u_k\sin^2(k\theta/2)$ and $-\log(1-s)\ge s$ for $0\le s<1$. Otherwise use
\[
 w(u)=2\sum_{j=1,3,\ldots,15}\frac{(y/(2+y))^j}{j}\le\log(1+y)
\]
by integrating the geometric series. The chord inequality in Lemma~\ref{outer} and Lemma~\ref{mod} now give
$-2\log|\phi_k|\ge w(u)\sin^2(k\theta/2)$.
Zeros satisfy the modulus conclusion directly.

Let $\Delta w(u)$ be the increase in the running maximum of these weights, starting at zero in the specified descending order. For each $k$ the prefixes containing $k$ occur consecutively from the start, so their increases sum to the largest applicable weight (zero for none). Hence
\[
 -\log|\Phi|\ge\tfrac12\sum_u S_{\fl{Lu}}\Delta w(u)
 \ge L\sigma,\qquad \sigma=\tfrac12\sum_u a(u)\Delta w(u).
\]
This sum gives the table. The original weight bounds the error by
$2\pi V^{3/2}e^{-L\sigma}\le38L^{9/2}e^{-L\sigma}$.
In each row $L_0\sigma>5$, so the bound decreases and is below $.010$ at $L_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
After symmetry and Lemma~\ref{finite}, assume \eqref{range}. For $nt\le2$, including $t=0$, Lemmas~\ref{center}, \ref{short} and \ref{outer} split the integral at $x=X$ and $\theta=\pi/n$, giving
$I>.780-.730-.001>0$.
For $nt>2$ the successive cuts are $x=X$, $z=.4$ and $z=\pi$. Lemmas~\ref{center}, \ref{near}, \ref{middle} and \ref{far} give
$I>.780-.621-.040-.010>0$.
The tilted second difference proves strict log-concavity. Section~1 proves sharpness.
\end{proof}

\appendix
\section{Arithmetic and reproducibility}
Run in the supplied \texttt{verify} directory with Python 3.8 or later (assertions enabled), GMP and OpenMP.
\begin{verbatim}
python bounds.py
python integrals.py
python outer.py
python long.py
python sharp.py
python audit.py
g++ -O3 -fopenmp finite.cpp -lgmpxx -lgmp -o finite
./finite
\end{verbatim}
The scripts check, in order, the moment table and \eqref{tests}, the three integrals using thousandths, Lemma~\ref{outer}, the long products, sharpness, and the grid and loop count. The compiled program checks Lemma~\ref{finite} with arbitrary precision coefficients, $11\,767\,053\,970$ direct and $15\,246\,177$ extension comparisons. Taking $r=5942$ removes the cap through degree $5941$.

All decisions use integers or exact fractions. Round outwards on scale $Q=10^9$, retaining extra powers until division. For $a/Q$ use $\fl{\sqrt{aQ}}/Q$ and one unit more for square roots. In \eqref{tests} use lower $T_0$ and upper $U_p$ throughout, checking denominator positivity. Take lower powers and roots before upper reciprocals, using scale $10^{23}$ for $1/\sqrt{D_i}$. Round $Y$ up in Lemma~\ref{middle} and take running maxima of lower weights before differencing in Lemma~\ref{far}.

Enclose $g$ by monotonicity on thousandths through $40$. At each grid point $s$, set $S=\sum_{j=0}^{80}2s^{2j}/(2j+2)!$ and let $T$ be its last term. The subsequent ratios are below $1/16$, so
\[
 1-1/S\le g(s)\le1-1/(S+T).
\]
Exact Horner evaluation with denominator $162!\cdot10^{480}$ verifies that the stored bounds enclose this interval. From $40$ use $[1-1/Q,1]$.
For $s\ge0$ bound $e^{-s}$ above by $(1+s/1024)^{-1024}$. Round the base and ten successive squares down on scale $10^{30}$, capping at $10^{35}$, then the reciprocal up on that scale.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}